\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[font=small,labelfont=bf,labelsep=period,hypcap=false]{caption}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\hypersetup{pdftitle={Every spider with eleven legs is graceful},
  pdfauthor={Bogdan Dumitru, Mihai Nacu},
  pdfsubject={Graceful labelings of spiders},
  pdfkeywords={graceful labeling, alpha-labeling, spider, graceful tree conjecture, computer-assisted proof},
  pdflang={en},bookmarksnumbered=true}
\usepackage{etoolbox}
\apptocmd{\thebibliography}{%
  \raggedright
  \setlength{\itemsep}{0.5\baselineskip}%
  \setlength{\parsep}{0pt}%
  \interlinepenalty=10000\relax
}{ }{\PackageError{paper}{Cannot set bibliography spacing}{}}

\newtheorem{thml}{Theorem}

\newtheorem{mytheorem}{Theorem}[section]
\newtheorem{mylemma}[mytheorem]{Lemma}
\newtheorem{myproposition}[mytheorem]{Proposition}

\theoremstyle{definition}
\newtheorem{mydefinition}[mytheorem]{Definition}

\newtheorem{myexample}[mytheorem]{Example}
\numberwithin{equation}{section}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ce}[1]{\left\lceil #1\right\rceil}
\newcommand{\dns}{\cite{DNS}}

\title{Every spider with eleven legs is graceful}
\author{Bogdan Dumitru \and Mihai Nacu}
\newcommand{\authoraddress}[2]{%
  \par\noindent #1\\
  Faculty of Mathematics and Computer Science, University of Bucharest, Romania\\
  \textit{Email address:} \href{mailto:#2}{\nolinkurl{#2}}\par\medskip}
\newcommand{\authoraddresses}{%
  \par\bigskip{\small
  \authoraddress{Bogdan Dumitru}{bogdan.dumitru@fmi.unibuc.ro}
  \authoraddress{Mihai Nacu}{mihainacu906@gmail.com}}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
A spider is a tree with at most one vertex of degree greater than two.
We prove that every spider with eleven legs is graceful, for all leg
lengths. More generally, a spider is graceful if at most eleven of its
legs have length at least two, whatever the number of its legs of length
one. Spiders with at most ten legs were known to be graceful, the cases of
eight, nine and ten legs being due to Sato. We divide the legs into two groups that meet
at the hub. By a theorem of Sato, four legs have an
\(\alpha\)-labeling with hub label \(0\) as soon as one of them has length
at least \(13\). For the other legs we construct graceful labelings with
hub label \(0\) from nested paths and from two new families of labelings
for pairs of legs. That these constructions suffice is a finite
computation if all legs have length at most \(60\), and a statement of
linear integer arithmetic otherwise. The proof is computer-assisted.
\end{abstract}

\section{Introduction}\label{sec:intro}

A \emph{graceful labeling} of a tree with \(m\) edges is a bijection from
its vertices to \(\{0,1,\dots,m\}\) such that the differences of the labels
along the edges are \(1,2,\dots,m\), each occurring once. The graceful tree
conjecture of Ringel and Kotzig asserts that every tree has such a
labeling~\cite{Rosa67}. It is open, and Gallian's survey~\cite{Gallian}
records what is known for special classes of trees.

For positive integers \(\ell_1,\dots,\ell_r\) let \(S(\ell_1,\dots,\ell_r)\)
be the tree obtained from \(r\) paths with \(\ell_1,\dots,\ell_r\) edges by
identifying one end of each. The common vertex is the \emph{hub} and the
paths are the \emph{legs}. These trees are called \emph{spiders}. They have
at most one branching vertex, and yet it is not known whether all of them
are graceful.

Huang, Kotzig and Rosa~\cite{HKR} proved that trees with at most four
leaves are graceful. Panpa, Imnang and Wasuanankul~\cite{Panpa} proved it
for spiders with at most five legs. For six legs the result is due to
Rhys~\cite{Rhys6} and for seven legs to Rhys~\cite{Rhys7} and
Sato~\cite{Sato7}. Recently Sato~\cite{Sato} settled
eight, nine and ten legs, with a proof checked in Lean. We prove the
following.

\begin{thml}\label{th:main}
Every spider with eleven legs is graceful. More generally, a spider is
graceful if at most eleven of its legs have length at least two.
\end{thml}

\medskip
\noindent\textbf{The idea of the proof.}
Divide the legs of a spider into two groups \(A\) and \(B\). Suppose that
the spider formed by \(A\) has a labeling with hub label \(0\) in which
every edge joins a small label to a large one, and that the spider formed
by \(B\) has a graceful labeling with hub label \(0\). A classical
construction then glues the two labelings at the hub. We call the group
\(A\) \emph{supplied}, as in~\cite{Sato}, and the group \(B\)
\emph{hub-zero}. Sato proved that any four legs are supplied if one of them
has length at least \(13\). With eleven legs it therefore remains to choose
the four legs so that the other seven are hub-zero.

This is the same scheme as for eight to ten legs, but the group \(B\) is now
larger. Some lists of seven legs have no hub-zero labeling that we know how
to construct. The choice of the four supplied legs must therefore depend on
the lengths, and sometimes \(A\) has to contain five or six legs. The
constructions known before do not suffice. They fail, for instance, when six
legs are short, three are longer and nearly equal, and the last two are
much longer.

\medskip
\noindent\textbf{Our contributions.}
The first ingredient is a construction for a group of legs whose labels
form nested bands (Lemma~\ref{lem:bands}). Its conditions are linear
inequalities in the leg lengths, and it accounts for most of the proof. The
second is a pair of constructions for two legs of very different or of
moderately different lengths (Lemmas~\ref{lem:long}
and~\ref{lem:four}). They remove the obstruction just described. The third
is the verification that these constructions, with a short list of known
ones, reach every list of eleven lengths.

We recall the gluing of labelings in Section~\ref{sec:glue} and the
theorems on supplied groups in Section~\ref{sec:supply}, where we also
reduce Theorem~\ref{th:main} to lists of eleven legs of length at least two.
Section~\ref{sec:bands} contains the nested bands and
Section~\ref{sec:pairs} the two constructions for pairs. If some leg is
longer than \(60\), we divide the lists of lengths into \(2048\) classes
according to parity and show in Section~\ref{sec:long} that in each class
finitely many rules cover all lists. Section~\ref{sec:short} deals with legs
of length at most \(60\). Section~\ref{sec:checks} describes the programs and
says what a reader has to trust. In Section~\ref{sec:twelve} we comment on
twelve legs.

The proof uses the theorems of Sato~\cite{Sato} on three and four legs, a
theorem of Masangkay~\cite{Masangkay} on spiders with two long legs, and
results from the supplement~\dns\ to our earlier work. We state
where each of these enters.

\section{Labelings and gluing}\label{sec:glue}

We write \([a,b]\) for the set of integers from \(a\) to \(b\). For a list
\(L=(\ell_1,\dots,\ell_r)\) of positive integers let
\[
 |L|=\sum_i\ell_i,\qquad K(L)=\sum_i\fl{\ell_i/2}.
\]
The spider \(S(L)\) has \(|L|\) edges. The order of the legs plays no role.
When we describe a labeling, we give for each leg the sequence of its labels
from the neighbor of the hub outwards.

\begin{mydefinition}\label{def:types}
Let \(L\) be a list of lengths and \(m=|L|\).
\begin{enumerate}
\item \(L\) is \emph{supplied} if \(S(L)\) has a graceful labeling with hub
label \(0\) and an integer \(\lambda\) such that every edge joins a label at
most \(\lambda\) to a label greater than \(\lambda\).
\item For \(k\ge0\), an \emph{offset-\(k\) labeling} of \(S(L)\) gives the hub
the label \(0\) and the other vertices the labels \([k+1,k+m]\), so that the
differences along the edges are \(1,\dots,m\).
\item \(L\) is \emph{hub-zero} if \(S(L)\) has an offset-\(0\) labeling, that
is, a graceful labeling with hub label \(0\).
\end{enumerate}
\end{mydefinition}

In a supplied list \(\lambda=K(L)\). Indeed the labels \([0,\lambda]\) are
those of the vertices at even distance from the hub, and there are
\(1+K(L)\) such vertices. An edge whose ends lie on different sides of
\(\lambda\) is said to \emph{cross}.

\begin{mylemma}[Gluing]\label{lem:glue}
Let \(A\) be a supplied list with \(K=K(A)\), and let \(B\) be a list.
\begin{enumerate}
\item If \(S(B)\) has an offset-\(K\) labeling, then \((A,B)\) is hub-zero.
\item If \(B\) is hub-zero, then \(S(A,B)\) is graceful, and so is every
spider obtained from it by adding legs of length one.
\end{enumerate}
\end{mylemma}
\begin{proof}
Let \(m=|A|\) and \(q=|B|\).

(1) Keep the labels of \(S(A)\) in \([0,K]\), add \(q\) to the others, and keep
the labels \([K+1,K+q]\) of \(S(B)\). The labels are now \([0,K]\),
\([K+1,K+q]\) and \([K+q+1,m+q]\) (Figure~\ref{fig:glue}). Every edge of
\(S(A)\) crosses, so its difference increases by \(q\). The differences are
therefore \([1,q]\) and \([q+1,q+m]\).

(2) If a spider is hub-zero with \(q\) edges, a new leg of length one can be
given the label \(q+1\). We may therefore add the new legs to \(B\) first.
Replace a label \(x\) of \(S(A)\) by \(K-x\) if \(x\le K\) and by
\(m+q+K+1-x\) otherwise, and add \(K\) to all labels of \(S(B)\). Both hubs
have the label \(K\). The other labels are \([0,K-1]\) and
\([K+q+1,m+q]\) on \(S(A)\), and \([K+1,K+q]\) on \(S(B)\). An edge of
\(S(A)\) of difference \(d\) now has difference \(m+q+1-d\). These are the
differences \([q+1,q+m]\), and \(S(B)\) keeps the differences \([1,q]\).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.072\linewidth,y=1cm,font=\small]
\draw[fill=black!12] (0,0) rectangle (3,0.55); \node at (1.5,0.275) {low labels of \(A\)};
\draw[fill=white] (3,0) rectangle (8,0.55); \node at (5.5,0.275) {labels of \(B\)};
\draw[fill=black!12] (8,0) rectangle (12,0.55); \node at (10,0.275) {high labels of \(A\)};
\node[below] at (0.15,0) {\(0\)}; \node[below] at (2.8,0) {\(K\)};
\node[below] at (3.5,0) {\(K{+}1\)}; \node[below] at (7.5,0) {\(K{+}q\)}; \node[below] at (11.6,0) {\(m{+}q\)};
\end{tikzpicture}
\caption{Gluing a supplied list \(A\) and an offset-\(K\) labeling of \(S(B)\).}
\label{fig:glue}
\end{figure}

Our constructions fill blocks of labels with paths that start at a
prescribed label.

\begin{mytheorem}[{Rosa~\cite{Rosa77}, Cattell~\cite{Cattell}; see also \cite[Lemma 2.7]{Sato}}]\label{th:paths}
Let \(n\ge1\).
\begin{enumerate}
\item For every \(x\in[1,n]\) there is a path through all labels \([1,n]\) that
starts at \(x\) and has the differences \(1,\dots,n-1\).
\item Let \(n=u+v\) with \(|u-v|\le1\). Call \([1,u]\) and \([u+1,n]\) the two
blocks. Let \(x\) be a label in a block that is at least as large as the
other one. Then there is a path as in (1) in which every edge joins the two
blocks, unless \(n\equiv1\pmod 4\), \(n\ge5\), and \(x\) is the middle
label of its block.
\end{enumerate}
\end{mytheorem}

We call a path as in (2) \emph{alternating}. If the two blocks of an
alternating path are moved apart by a distance \(g\), then all its
differences increase by \(g\). We shall use this repeatedly. We also need
the end of the path.

\begin{mylemma}\label{lem:end}
If \(n=2r\), the two ends of an alternating path differ by \(r\).
\end{mylemma}
\begin{proof}
The ends lie in different blocks. Let them be \(F\le r<E\). Adding the
differences vertex by vertex gives
\(r(2r-1)=2\sum_{j=r+1}^{2r}j-2\sum_{j=1}^{r}j-E+F=2r^2-E+F\).
\end{proof}

\section{Supplied groups and legs of length one}\label{sec:supply}

\begin{mytheorem}[Sato {\cite[Theorems 3.1--3.3]{Sato}}]\label{th:sato}
Let \(2\le a\le b\le c\le d\).
\begin{enumerate}
\item \((a,b)\) is supplied unless \((a,b)=(2,2)\).
\item \((a,b,c)\) is supplied unless it is one of
\((2,2,2)\), \((2,2,3)\), \((2,2,4)\), \((2,2,6)\), \((2,3,3)\), \((2,4,4)\),
\((3,3,3)\), \((3,4,4)\), \((4,4,4)\), \((4,4,5)\), \((4,4,6)\).
\item \((a,b,c,d)\) is supplied if \(d\ge13\).
\end{enumerate}
\end{mytheorem}

Part (1) goes back to Rosa. The proof of (3) is the main part of~\cite{Sato}.
All of these statements are formalized in Lean~\cite{SatoLean}. A single leg
\(\ell\) is supplied by the labels \(0,\ell,1,\ell-1,2,\dots\) along the leg.
Larger supplied groups are obtained by adding long legs one at a time.

\begin{mylemma}[Attaching a long leg]\label{lem:attach}
Let \(A\) be supplied with \(K=K(A)\). If \(\ell\ge2K+1\) and
\(\ell\ne4K+1\), then \((A,\ell)\) is supplied.
\end{mylemma}
\begin{proof}
Let \(m=|A|\). Keep the labels of \(S(A)\) in \([0,K]\) and add \(\ell\) to the
others, which raises the differences to \([\ell+1,\ell+m]\). The labels
\([K+1,K+\ell]\) are free. Put \(r=\fl{\ell/2}\) and divide them into a lower
block of \(r\) labels and an upper block of \(\ell-r\) labels. The new leg
runs through them along an alternating path that starts at \(\ell\). This
start lies in the upper block, because \(\ell\ge K+r+1\). If
\(\ell=4j+1\), the middle of the upper block is \(K+3j+1\), and this equals
\(\ell\) only if \(K=j\). Hence the path exists. Its differences are
\([1,\ell-1]\), and the edge from the hub has difference \(\ell\). Every edge
joins a label at most \(K+r\) to a larger one.
\end{proof}

We can now reduce Theorem~\ref{th:main} to the following statement.

\begin{thml}\label{th:eleven}
Let \(L\) be a list of eleven integers, all at least two. Then \(L\) is
hub-zero, or \(L\) can be divided into a supplied list and a hub-zero list.
\end{thml}

\begin{proof}[Proof of Theorem~\ref{th:main} from Theorem~\ref{th:eleven}]
Let the spider have \(r\le11\) legs of length at least two and \(u\) legs of
length one. If \(r=11\), we apply Theorem~\ref{th:eleven}. In the first case
we add the legs of length one by giving them the next labels, and in the
second we use Lemma~\ref{lem:glue}(2).

Let \(r\le10\). If \(r+u\le7\), the result is known
\cite{Panpa,Rhys6,Rhys7,Sato7}. Otherwise choose eight, nine or ten legs that
include all legs of length at least two. Sato's proof gives
this spider a labeling that he calls low-cut~\cite[Definition 2.3]{Sato}, and
a leg of length one can be added to a spider with such a
labeling, which is again low-cut~\cite[Lemma 2.5]{Sato}. In the formalization
these are the theorems \texttt{reduce810} and \texttt{Low.unit}. We add the
remaining legs one at a time.
\end{proof}

The rest of the paper is devoted to Theorem~\ref{th:eleven}. We always write
\(L=(\ell_1,\dots,\ell_{11})\) with \(2\le\ell_1\le\dots\le\ell_{11}\).

\section{Nested bands}\label{sec:bands}

By Lemma~\ref{lem:glue}(1) a list \(B\) is hub-zero if it can be divided into
a supplied list \(A'\) and a list \(J\) for which \(S(J)\) has an offset-\(K(A')\)
labeling. We now construct such labelings. An offset-\(k\) labeling may be
described as follows. Label the vertices other than the hub by \([1,N]\),
where \(N=|J|\), and add \(k\) at the end. An edge from the hub to the label
\(x\) then has difference \(x+k\).

\begin{mylemma}[Nested bands]\label{lem:bands}
Let \(n_1,\dots,n_b\) be the lengths in \(J\), in any order, and let
\(R_i=n_i+n_{i+1}+\dots+n_b\). For \(i=1,\dots,b-1\) write \(n_i=u_i+v_i\) with
\(|u_i-v_i|\le1\), and let the leg \(n_i\) take the \(u_i\) lowest and the
\(v_i\) highest labels of \([1,N]\) that are not yet taken. Let the leg \(n_b\)
take the remaining labels. Let \(k\ge0\).
\begin{enumerate}
\item Suppose that the numbers \(R_1-k,\dots,R_b-k\) belong to different
legs, and that for \(i<b\) the number belonging to \(n_i\) lies in a
block of this leg that is at least as large as the other one and, if
\(n_i\equiv1\pmod4\), is not the middle label of its block. Then \(S(J)\)
has an offset-\(k\) labeling.
\item If moreover \(n_i=n_{b-i}\) for \(1\le i<b\) and \(k\le n_b-1\), then
\(S(J)\) also has an offset-\((n_b-1-k)\) labeling.
\end{enumerate}
\end{mylemma}
\begin{proof}
(1) When the leg \(n_i\) is reached, the free labels form an interval of
\(R_i\) labels. For \(i<b\) its two blocks are separated by the \(R_{i+1}\)
labels that remain. We label the leg by an alternating path
that starts at the number \(R_j-k\) belonging to it. Its differences are
\([R_{i+1}+1,R_i-1]\). The last leg takes a path as in
Theorem~\ref{th:paths}(1), with the differences \([1,R_b-1]\). The differences
that do not occur are \(R_1,\dots,R_b\). After adding \(k\), the legs
start at the labels \(R_1,\dots,R_b\), and these are the differences of the
edges at the hub.

(2) The assumption gives \(R_i+R_{b+1-i}=N+n_b\). Replace every label
\(x\ne0\) of the labeling in (1) by \(N+n_b-x\). The differences inside the legs do
not change, the labels at the hub are permuted, and the interval
\([k+1,k+N]\) becomes \([n_b-k,n_b-k+N-1]\).
\end{proof}

\begin{myexample}\label{ex:bands}
Let \(J=(12,7,14,9)\), in this order, and \(k=8\). Then \(N=42\) and
\((R_1,R_2,R_3,R_4)=(42,30,23,9)\), so that the numbers \(R_i-k\) are
\(34,22,15,1\). The blocks of the legs are
\[
 [1,6]\cup[37,42],\qquad [7,9]\cup[33,36],\qquad
 [10,16]\cup[26,32],\qquad [17,25].
\]
They contain \(1,34,15,22\), respectively, and the conditions of the lemma
hold. After adding \(8\) we obtain, for example,
\begin{align*}
 12:&\ 9,50,10,49,11,48,12,47,13,46,14,45 &
 7:&\ 42,16,41,17,44,15,43\\
 14:&\ 23,34,24,36,22,35,20,38,21,37,18,40,19,39 &
 9:&\ 30,28,29,26,31,27,33,25,32.
\end{align*}
Since \((4,5,8)\) is supplied and \(K(4,5,8)=8\), the list
\((4,5,7,8,9,12,14)\) is hub-zero. Figure~\ref{fig:bands} shows the blocks.
\end{myexample}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.0205\linewidth,y=1cm,font=\small]
\foreach \a/\b/\c/\n in {1/6/black!28/12,7/9/white/7,10/16/black!14/14,17/25/black!5/9,26/32/black!14/14,33/36/white/7,37/42/black!28/12}
 {\draw[fill=\c] (\a-1,0) rectangle (\b,0.55); \node at ({(\a-1+\b)/2},0.275) {\(\n\)};}
\foreach \x/\l in {1/9,15/23,22/30,34/42} {\draw[->] (\x-0.5,1.0)--(\x-0.5,0.6); \node[above] at (\x-0.5,0.95) {\(\l\)};}
\node[below] at (0.5,0) {\(9\)}; \node[below] at (41.5,0) {\(50\)};
\end{tikzpicture}
\caption{The blocks of the four legs in Example~\ref{ex:bands}. The arrows
mark the labels at which the legs start. These are also the differences of the
edges at the hub.}
\label{fig:bands}
\end{figure}

Two more operations enlarge a group of legs with a known labeling.

\begin{mylemma}[An outer leg {\cite[Lemma S4.1]{DNS}}]\label{lem:outer}
Let \(\ell\ge2\) and \(0\le s\le\ce{\ell/2}-1\), and suppose that
\(\ell\ne4s+1\). If \(S(J)\) has an offset-\((s+\fl{\ell/2})\) labeling, then
\(S(J,\ell)\) has an offset-\(s\) labeling.
\end{mylemma}
\begin{proof}
Let \(N=|J|\) and \(u=\fl{\ell/2}\). The labels of \(S(J)\) are
\([s+u+1,s+u+N]\). The new leg takes the block \([s+1,s+u]\) below and the
block \([s+u+N+1,s+N+\ell]\) above them, along an alternating path with
differences \([N+1,N+\ell-1]\) that starts at \(N+\ell\). This start lies in the
upper block by the bound on \(s\). If \(\ell=4j+1\), the middle of that block
is \(s+3j+N+1\), which equals \(N+\ell\) only if \(s=j\).
\end{proof}

\begin{mylemma}[Subdivision {\cite[Theorem S1.15]{DNS}}]\label{lem:sub}
If \(S(\ell_1,\dots,\ell_r)\) has an offset-\(s\) labeling and \(d\ge1\), then
\(S(d\ell_1,\dots,d\ell_r)\) has an offset-\(k\) labeling for
\(ds\le k\le ds+d-1\).
\end{mylemma}

Starting with legs of length one and \(s=0\), we see that
\(S(a,\dots,a)\) has an offset-\(k\) labeling for \(0\le k\le a-1\).

Table~\ref{tab:rules} lists all constructions of offset labelings that are
used for lists with a leg longer than \(60\). Any of them may be followed by
outer legs as in Lemma~\ref{lem:outer}. The last column says how often each is
used in Section~\ref{sec:long}.

\begin{table}[htbp]
\caption{Sources of offset-\(k\) labelings of \(S(J)\) for lists with a leg longer than \(60\).}
\label{tab:rules}
\centering\small
\begin{tabular}{@{}p{0.50\linewidth}p{0.28\linewidth}r@{}}
\toprule
List \(J\) and offsets & Source & Uses\\
\midrule
One to six legs in any order & Lemma~\ref{lem:bands} & \(646\,815\)\\
Two legs of moderately different length & Lemma~\ref{lem:four} & \(36\,472\)\\
Two legs of very different length & Lemma~\ref{lem:long} & \(19\,475\)\\
\((a,b)\ne(2,2),(3,3)\), \(k=a+b-2\) & \cite[Theorem S4.6]{DNS} & \(17\,799\)\\
Two to six legs with at most \(22\) edges & \(1\,260\) explicit labelings & \(17\,591\)\\
\((a,a)\), \(a\ge5\) odd, \(2k\le3a-5\), and \((a,a+2)\), \(a\ge7\) odd,
\(a\le k\), \(2k\le3a-1\) & \cite[Prop. S6.29, S6.31]{DNS} & \(2\,574\)\\
Two legs, the shorter one of length \(10\) to \(220\) & Lemma~\ref{lem:table} & \(563\)\\
\((a,\dots,a)\), \(0\le k\le a-1\) & Lemma~\ref{lem:sub} & \(551\)\\
Multiples of a spider from \cite{ShanZhong}, \cite[S2.3, S4.5]{DNS} or Lemma~\ref{lem:bands}
& Lemma~\ref{lem:sub} & \(348\)\\
\((a,b,2,\dots,2)\), \(3\le a\le b\), \(k=0\) & Masangkay~\cite{Masangkay} & \(283\)\\
Four lists of seven legs, \(k=0\) & Section~\ref{sec:long} & \(37\)\\
\midrule
&& \(742\,508\)\\
\bottomrule
\end{tabular}
\end{table}

\section{Two constructions for a pair of legs}\label{sec:pairs}

Let \(c\) and \(e\) be the lengths of two legs, and put \(N=c+e\). For a nested
band the leg that is reached first is used up at once. In this section we
let the two legs take turns. We label by \([1,N]\) and add \(k\) at the
end, as before. The hub then behaves like a vertex with the label \(-k\).

\subsection{One step}
Suppose that the free labels form an interval \(I\) of \(R\) labels and that the
differences \([1,R]\) are free. Let a leg end at a label \(x\) outside \(I\).
The \emph{distance} of this end is the number \(s\) of labels between \(x\)
and \(I\). The end of \(I\) next to \(x\) is the \emph{near} end and the other one
is the \emph{far} end. A leg that has not yet started ends at the hub, so at
the beginning its distance is \(k\) and its near end is the lower one.

Continue the leg by the label \(y\in I\) with \(|x-y|=R\). This is the
\((s+1)\)-st label from the far end, and the \((R-s)\)-th from the near end.
It exists if \(s\le R-1\).

\begin{mylemma}[One step]\label{lem:step}
In this situation the leg can be continued by \(n\) labels so that it uses the
\(n\) largest free differences and leaves an interval of \(R-n\) free labels,
in each of the following cases.
\begin{enumerate}
\item[\textup{(F)}] \(n=R\) and \(s\le R-1\).
\item[\textup{(S)}] \(n=2r<R\) and \(s\le r-1\). The leg takes \(r\) labels at each
end of \(I\). Its new end has the same near end and the same distance \(s\).
\item[\textup{(C)}] \(n<R\) and \(1\le R-s\le\ce{n/2}\), and
\(2(R-s)\ne\ce{n/2}+1\) if \(n\equiv1\pmod 4\), \(n\ge5\). The leg takes
\(\ce{n/2}\) labels at the near end and \(\fl{n/2}\) at the far end. If \(n\) is
even, the near and the far end are exchanged and the new distance is
\(R-s-1\).
\end{enumerate}
The distance of the other leg increases by the number of labels taken at its
near end.
\end{mylemma}
\begin{proof}
Case (F) is Theorem~\ref{th:paths}(1). In the other cases the first difference
is \(R\), and we continue from \(y\) by an alternating path on the two blocks.
The blocks are separated by \(R-n\) labels, so its differences are
\([R-n+1,R-1]\). In case (S) the label \(y\) lies in the far block, and in case (C) in
the near block at position \(R-s\), which by assumption is not the excluded
one. If \(n=2r\), then by Lemma~\ref{lem:end} the path ends in the other block,
at the position that differs by \(r\) when the gap is ignored. In case (S) this is the \((s+1)\)-st label
of the near block, counted from the free interval that remains. In case
(C) it is the \((R-s)\)-th label of the far block, counted in the same way.
\end{proof}

If the steps together use all \(N\) labels, they use every difference from \(1\) to
\(N\) once, and adding \(k\) to all labels gives an offset-\(k\) labeling of
\(S(c,e)\).

\subsection{A leg that is much longer}

\begin{mylemma}\label{lem:long}
Let \(c\ge6\), and \(c\ge11\) if \(c\equiv1\pmod4\). Let \(k\ge0\) and suppose that
\begin{align}
 4k&\le e+\fl{c/2}-3,\label{eq:long1}\\
 k&\le e-2\fl{c/2}-3\ce{c/2}-7.\label{eq:long2}
\end{align}
Then \(S(c,e)\) has an offset-\(k\) labeling. In particular this holds if
\(k\le c-1\) and \eqref{eq:long2} is satisfied, and also if \(k\le2c-1\) and
\(e\ge8c-\fl{c/2}-1\).
\end{mylemma}
\begin{proof}
Put \(h=\ce{c/2}\). Choose \(t\in\{h-2,h-1,h\}\) such that \(N-k-t\) is divisible
by \(3\), and let
\[
 m=\frac{N-k-t}{3},\qquad f=e-2m.
\]
We use three steps (Figure~\ref{fig:pairs}, top).

\emph{Step 1.} The long leg takes \(2m\) labels as in (S), with \(R=N\) and
\(s=k\). This requires \(k\le m-1\). Its end keeps the distance \(k\).

\emph{Step 2.} The leg \(c\) takes all its \(c\) labels as in (C). Now \(R=N-2m\), and the
hub has distance \(k+m\), so that \(R-s=N-k-3m=t\). We have
\(1\le t\le h\). If \(c\equiv1\pmod4\), then \(h\ge7\) and
\((h+1)/2<h-2\le t\), so \(t\) is not the excluded position.

\emph{Step 3.} The long leg takes the remaining \(f\) labels as in (F). Its
distance has become \(k+h\), and we need \(k+h\le f-1\).

It remains to check the two inequalities. Since \(t\le h\),
\[
 3m\ge N-k-h=e-k+\fl{c/2}\ge3k+3
\]
by \eqref{eq:long1}. Since \(t\ge h-2\),
\[
 3f=3e-6m\ge3e-2(N-k-h+2)=e+2k-2\fl{c/2}-4\ge3(k+h+1)
\]
by \eqref{eq:long2}.

If \(k\le c-1\) and \eqref{eq:long2} holds, then
\(4k\le e-2\fl{c/2}-3h-7+3(c-1)=e+\fl{c/2}-10\), which is
\eqref{eq:long1}. Let \(k\le2c-1\) and \(e\ge8c-\fl{c/2}-1\). Then
\(4k+3\le8c-1\le e+\fl{c/2}\), and
\(k+2\fl{c/2}+3h+7\le4c+h+6\le8c-\fl{c/2}-1\le e\).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.0105\linewidth,y=1cm,font=\footnotesize]
\begin{scope}[yshift=1.5cm]
\foreach \a/\b/\c/\n in {0/20/black!22/{\(m\)},20/29/white/{\(\lceil c/2\rceil\)},29/51/black!22/{\(f\)},51/60/white/{\(\lfloor c/2\rfloor\)},60/80/black!22/{\(m\)}}
 {\draw[fill=\c] (\a,0) rectangle (\b,0.55); \node at ({(\a+\b)/2},0.275) {\n};}
\end{scope}
\foreach \a/\b/\c/\n in {0/17/black!22/{\(p\)},17/25/white/{\(q\)},25/38/black!22/{\(\lceil e/2\rceil{-}p\)},38/46/white/{\(c{-}2q\)},46/58/black!22/{\(\lfloor e/2\rfloor{-}p\)},58/66/white/{\(q\)},66/83/black!22/{\(p\)}}
 {\draw[fill=\c] (\a,0) rectangle (\b,0.55); \node at ({(\a+\b)/2},0.275) {\n};}
\end{tikzpicture}
\caption{The numbers of labels taken in Lemma~\ref{lem:long} (top) and
Lemma~\ref{lem:four} (bottom). The leg \(e\) is shaded.}
\label{fig:pairs}
\end{figure}

\subsection{Legs of moderately different length}

\begin{mylemma}\label{lem:four}
Let \(c,e\ge1\) and \(k\ge0\). Put \(w=1\) if \(e\) is even and \(w=2\) if \(e\) is odd.
Suppose that
\begin{align}
 4k&\le c+e-6,\label{eq:f0}\\
 k&\ge c+e-3\ce{e/2}+9w-1,\label{eq:f1}\\
 k&\ge e+9\fl{e/2}-6\ce{e/2}-8c+18w+36,\label{eq:f2}\\
 2k&\le2c+2e-3\ce{e/2}-20.\label{eq:f3}
\end{align}
Then \(S(c,e)\) has an offset-\(k\) labeling.
\end{mylemma}
\begin{proof}
Put \(T=c+e-k\), choose \(t\in\{1,2,3\}\) such that \(T-t\) is divisible by \(3\), and
let \(p=(T-t)/3\). For an integer \(q\) to be chosen, we use four steps
(Figure~\ref{fig:pairs}, bottom).

\emph{Step 1.} The leg \(e\) takes \(2p\) labels as in (S), with \(s=k\). This requires
\(k\le p-1\), and \(3p\ge T-3\ge3k+3\) by \eqref{eq:f0}.

\emph{Step 2.} The leg \(c\) takes \(2q\) labels as in (C). Here \(R=N-2p\) and
\(s=k+p\), so \(R-s=T-3p=t\). This requires \(t\le q\). Afterwards the near end of
this leg is the upper one, and its distance is \(t-1\).

\emph{Step 3.} The leg \(e\) takes its remaining \(e-2p\) labels as in (C). Here
\(R=N-2p-2q\) and \(s=k+q\), so that \(R-s=T-2p-3q\). Denote this number by \(x\). We need
\(1\le x\le\ce{e/2}-p\). If \(e\) is odd, there may be one excluded value of \(x\).

\emph{Step 4.} The leg \(c\) takes the last \(c-2q\) labels as in (F). Its distance is
\(t-1+\fl{e/2}-p\), and this must be at most \(c-2q-1\).

Altogether we need an integer \(q\ge3\) with
\[
 A\le3q\le B,\qquad 2q\le C,
\]
where
\[
 A=T-p-\ce{e/2},\qquad B=T-2p-1,\qquad C=c-t-\fl{e/2}+p,
\]
such that \(x\) is not the excluded value. If \(q\) increases by one, \(x\) decreases by
three. Hence it is enough that \(w\) consecutive values of \(q\) satisfy the
inequalities. We take \(q=\ce{A/3},\dots,\ce{A/3}+w-1\). These numbers are at most
\((A+3w-1)/3\).

We have \(3q\le B\) if \(B-A=\ce{e/2}-p-1\ge3w-1\), and this follows from
\eqref{eq:f1} since \(p\le(T-1)/3\). We have \(2q\le C\) if
\(2A+6w-2\le3C\). Multiplying by three and inserting \(3p=T-t\) we obtain the
equivalent inequality
\[
 T-6\ce{e/2}+9\fl{e/2}-9c+14t+18w-6\le0,
\]
which follows from \eqref{eq:f2} since \(t\le3\). Finally \(q\ge3\) if \(A\ge7\).
This follows from \eqref{eq:f3}, since
\(A\ge T-(T-1)/3-\ce{e/2}\).
\end{proof}

We apply the lemma only if \(k\le c-1\) and \(\fl{e/2}\ge20\), which implies
\eqref{eq:f3}. Condition \eqref{eq:f0} holds in each of the following cases:
\(e\ge3c+2\); \(e\le3c-6\) and \(k\le\fl{e/2}-\ce{c/2}\); \(e\ge c+4D+6\) and
\(k\le\fl{c/2}+D\) for a number \(D\ge0\). In this form all conditions are
linear.

\subsection{Tables for legs of medium length}
Between the two lemmas there remain gaps in which the shorter leg has bounded
length. There we use labelings found by computer.

\begin{mylemma}\label{lem:table}
The spider \(S(c,e)\) has an offset-\(k\) labeling in the following cases.
\begin{enumerate}
\item \(12\le c\le220\), \(e\ge c+8\), \(\fl{c/2}-1\le k\le c+24\) and \(4k\le c+e-2\).
\item \(10\le c\le60\), \(k\le c-1\) and \(e\ge3c+6\).
\item \(10\le c\le60\), \(k\le\min(c-1,\fl{c/2}+D)\) and \(e\ge c+4D+g(D)\), where
\(g(0)=18\), \(g(2)=16\), \(g(4)=8\) and \(g(D)=2\) for \(D\in\{6,10,14,18,24\}\).
\end{enumerate}
\end{mylemma}
\begin{proof}
If \(e\) is large compared with \(c\), we use Lemma~\ref{lem:long}. For each \(c\) only
finitely many pairs \((e,k)\) remain. For each of them a search over sequences of paths
gives a labeling. Every path except the last is alternating on two blocks at the two ends of the
free interval. The last one takes all remaining labels as in Theorem~\ref{th:paths}(1). The table for (1) contains
labelings for \(2\,688\,301\) triples \((c,e,k)\), and the table for (2) and (3) for
\(161\,529\). The search also covered some triples outside the stated ranges. For \(115\) and
\(36\,984\) of these, respectively, it found no labeling, and they are not used.
A separate program builds every labeling and checks its labels and differences.
\end{proof}

\section{Lists with a leg longer than sixty}\label{sec:long}

\subsection{Rules}
We now combine the constructions. A \emph{rule} divides the eleven legs, given
by their positions in the sorted list, into three groups.
\begin{enumerate}
\item Four legs, one of which has length at least \(13\). They are supplied by
Theorem~\ref{th:sato}(3). In addition up to two legs are attached to them by
Lemma~\ref{lem:attach}. These four to six legs form \(A\).
\item A supplied group \(A'\), possibly empty. It starts from a single leg, a pair other than
\((2,2)\), a triple with a leg of length at least \(7\), four legs as in (1), four equal
odd legs of length at least \(7\) \cite[Section S10.8]{DNS}, or one of \(414\) lists of three
or four legs with at most \(35\) edges and an explicit labeling. Further legs
may be attached by Lemma~\ref{lem:attach}.
\item The remaining legs \(J\), with an offset-\(K(A')\) labeling from
Table~\ref{tab:rules}.
\end{enumerate}
If the conditions of a rule hold, then \(B=(A',J)\) is hub-zero, and \(L\) is
divided as in Theorem~\ref{th:eleven}.

Write \(\ell_i=2h_i+p_i\) with \(p_i\in\{0,1\}\), and fix the parities
\(p=(p_1,\dots,p_{11})\). Then \(K(A')\) is the sum of the \(h_i\) with \(i\in A'\),
and all block sizes in Lemma~\ref{lem:bands} are linear
in the \(h_i\). Hence the conditions of a rule are linear inequalities
\(g(h)\ge0\) and disequalities \(g(h)\ne0\) with integer
coefficients. We denote by \(Q_\rho\) the set of all integer points
\(h=(h_1,\dots,h_{11})\) that satisfy the conditions of the rule \(\rho\).

\begin{myexample}\label{ex:rule}
Let \(p=(0,1,1,0,1,0,0,1,0,1,0)\). We take \(A=(\ell_8,\ell_9,\ell_{10},\ell_{11})\),
\(A'=(\ell_1,\ell_2,\ell_4)\), and \(J=(\ell_6,\ell_3,\ell_7,\ell_5)\) in this
order. Put \(K=h_1+h_2+h_4\). As in Example~\ref{ex:bands} we
require that the numbers \(R_i-K\) lie in \(\ell_5\) for \(i=2\), in the lower blocks of
\(\ell_6\) and \(\ell_7\) for \(i=4\) and \(i=3\), and in the upper
block of \(\ell_3\) for \(i=1\). We obtain the conditions \(\ell_{11}\ge13\),
\(\ell_4\ge7\),
\begin{gather*}
 1\le \ell_5-K\le h_6,\qquad h_6\le K\le h_6+h_3,\qquad
 2(K-h_6)\ne h_3,\\
 h_6+h_3+1\le\ell_5+\ell_7-K\le h_6+h_3+h_7,\\
 h_6+h_3+h_7+1\le\ell_3+\ell_5+\ell_7-K\le h_6+h_3+h_7+\ell_5 .
\end{gather*}
They hold for \(L=(4,5,7,8,9,12,14,21,26,33,70)\), which is the list of
Example~\ref{ex:bands} with four more legs, and for infinitely many other
lists with the same parities.
\end{myexample}

\subsection{The covering}
Let \(D_p\) be the set of integer points \(h\) with
\[
 \ell_1\ge2,\qquad \ell_1\le\ell_2\le\dots\le\ell_{11},\qquad \ell_{11}\ge61 .
\]

\begin{myproposition}[computer-assisted]\label{prop:cover}
For each of the \(2048\) parity vectors \(p\) there is a finite set \(\mathcal R_p\)
of rules such that
\[
 D_p\subseteq\bigcup_{\rho\in\mathcal R_p}Q_\rho .
\]
Consequently Theorem~\ref{th:eleven} holds if \(\ell_{11}\ge61\).
\end{myproposition}

For a fixed \(p\) the claim says that a formula has no solution in integers. The formula
consists of the inequalities of \(D_p\) and, for each rule, of the
statement that at least one of its conditions fails. Such questions are
decidable, and we use the solver Z3~\cite{Z3}. The rules themselves come from a
loop. Given a set of rules, the solver either proves that they cover \(D_p\) or
returns a list \(L\) outside all of them. In the second case we add a
rule that contains \(L\) and as many other uncovered lists as possible, and
repeat. How the rules were found is irrelevant for the proof.

The rules for groups \(B\) of five, six and seven legs were prepared in advance. This
library has \(55\,118\) entries for the \(224\) parity vectors of these lengths.
For a few parity vectors the loop stopped at lists such as
\((8,8,8,8,8,8,17,17,17,62,64)\). We then added an explicit hub-zero labeling for
\((5^6,61)\), \((8^6,17)\), \((10^6,21)\) or \((12^6,25)\), where
\(a^6\) stands for six legs of length \(a\).

For \(2003\) of the parity vectors the solver proved the covering in one
question. For the other \(45\) it did not finish, although no uncovered list was found. We divided
\(D_p\) into cases. A case is given by conditions \(g(h)\ge0\) or \(g(h)\le-1\), and it
is divided further along a condition of one of the rules until few
rules suffice for it. The cases form a binary tree in which the two
sides of every division are present, so they cover \(D_p\). Table~\ref{tab:cover} gives the numbers.

\begin{table}[htbp]
\caption{The covering for lists with a leg longer than \(60\).}
\label{tab:cover}
\centering\small
\begin{tabular}{lr}
\toprule
Parity vectors & \(2\,048\)\\
\quad proved in one question & \(2\,003\)\\
\quad proved by cases (\(71\,428\) cases in total) & \(45\)\\
\midrule
Rules, counted separately for each parity vector & \(742\,508\)\\
\quad least, average and largest number for one vector & \(140,\ 363,\ 626\)\\
\midrule
Rules with \(4\) legs in \(A\) and \(7\) in \(B\) & \(705\,330\)\\
Rules with \(5\) legs in \(A\) and \(6\) in \(B\) & \(36\,501\)\\
Rules with \(6\) legs in \(A\) and \(5\) in \(B\) & \(677\)\\
\bottomrule
\end{tabular}
\end{table}

The two constructions of Section~\ref{sec:pairs} occur for \(2032\) of the \(2048\) parity
vectors. Before we had them, the loop stopped for many of the vectors that we tried, at lists with
six legs of length at most \(12\), three longer legs of nearly equal length,
and two legs that are much longer.

\section{Lists with legs of length at most sixty}\label{sec:short}

\begin{myproposition}[computer-assisted]\label{prop:short}
Theorem~\ref{th:eleven} holds if \(\ell_{11}\le60\).
\end{myproposition}

There are \(1\,823\,810\,410\,032\) sorted lists of eleven integers
from \(2\) to \(60\). Theorem~\ref{th:sato}(3) reduces this number considerably.
Suppose first that \(\ell_{11}\ge13\). If \((\ell_1,\dots,\ell_7)\) is hub-zero, we are
done, because the four longest legs are supplied. A program goes through all
\(696\,190\,560\) lists of seven integers from \(2\) to \(60\) and applies the
constructions described below. It finds a hub-zero labeling for all but \(4\,411\,829\) of them. These can be
continued to \(10\,223\,706\,497\) lists \(L\) with \(\ell_{11}\ge13\). For each
such \(L\) the program looks for four other legs that are supplied and leave a
hub-zero group. This succeeds for all but four lists, and those are
settled by a group \(A\) of three, five or six legs.

Now let \(\ell_{11}\le12\). There are \(352\,716\) such lists. The program divides
\(249\,683\) of them into four supplied and seven hub-zero legs, and \(103\,023\) into
groups of other sizes. For the remaining \(10\) lists, such as
\((2^{11})\), \((2^{10},3)\) and \((4^{11})\), we give
hub-zero labelings of the whole spider explicitly.

The program works with tables. For every list of up to six legs it stores whether the list is
supplied, and for every list of up to four legs the set of all offsets
\(k\) for which it knows a labeling. For longer lists the offsets are computed when they are
needed. It uses the following constructions.
\begin{enumerate}
\item Supplied groups: Theorem~\ref{th:sato}, Lemma~\ref{lem:attach}, and four equal odd
legs \cite[Section S10.8]{DNS}.
\item Offsets: Lemmas~\ref{lem:bands}, \ref{lem:outer} and~\ref{lem:sub}, and for
pairs also the intervals in \cite[Sections S4.1--S4.4, S6.3]{DNS}.
\item Hub-zero groups: Lemma~\ref{lem:glue}(1), all lists of three
legs~\cite[Theorem 3.2]{Panpa}, lists of four legs with a leg of length at most five or of the form
\((a,a,b,b)\) \cite[Lemmas S2.3, S4.9]{DNS}, and lists with at most two legs longer
than two~\cite{ShanZhong,Masangkay}.
\item Explicit labelings for \(1\,028\) spiders with at most six legs and at
most \(22\) edges.
\end{enumerate}
Propositions~\ref{prop:cover} and~\ref{prop:short} together prove
Theorem~\ref{th:eleven}, and hence Theorem~\ref{th:main}.

\section{Computer verification}\label{sec:checks}

We describe what the programs check, and what they do not check.

\subsection{Rules and covering}
The rules were found by programs in C and Python. With the conditions computed by these
programs, the solver proved the covering for all \(2048\) parity vectors.

In the repository each rule is stored only as a short recipe, for instance the groups \(A\),
\(A'\) and \(J\) and the order of the legs in Lemma~\ref{lem:bands}. A separate checker
derives the conditions of the rule from the lemmas of this paper. We compared the two
sets of conditions for all \(742\,508\) rules. Every derived condition is among those used
by the solver, so the derived rules cover at least the same lists. The checker also tests that
every tree of cases is complete.

With the checker the solver can be asked again, now with the derived conditions, either in
one question or case by case. As an optional control it leaves out one rule,
in a sample of the cases if there are many, and the solver has to find an uncovered list.

\subsection{Short legs}
The computation in Section~\ref{sec:short} takes about \(13\) minutes on a machine with
\(32\) threads. It gives no certificate. The result rests on the correctness of one C program
of about \(250\) lines.

\subsection{Explicit labelings and tables}
All explicit labelings were checked directly, that is, the labels and the
differences along the edges were computed and compared with the definition. This
concerns \(12\,831\) labelings of small spiders, the \(10\) labelings in
Section~\ref{sec:short}, the four labelings in Section~\ref{sec:long} and all labelings
in Lemma~\ref{lem:table}. As a test of Lemmas~\ref{lem:long} and~\ref{lem:four}, which
are proved above, we also built \(90\,000\) and \(83\,791\) labelings by following the two
proofs and checked each of them.

\subsection{What has to be trusted}
Apart from the arguments in this paper the proof depends on the following.
\begin{enumerate}
\item The theorems quoted from~\cite{Sato}. We have read the paper and the statements
in the Lean source, but we have not rebuilt the formal proof.
\item The results quoted from~\cite{Masangkay,ShanZhong,DNS} and, for spiders with at most seven
legs in total, from~\cite{Rhys6,Rhys7,Sato7}. These are preprints.
\item The solver Z3, and the programs described in this section.
\end{enumerate}
No part of our own argument has been formalized.

\subsection{Reproducibility}
The checker, the program for short legs, the rules, the case trees, the tables and the explicit
labelings are available at
\url{https://github.com/bogdan27182/graceful-11-arm-paper}, in the folder \texttt{11},
with instructions. The programs that found the rules are not included, and they are not needed for
checking them. The search took about nine hours on five machines with \(204\) processor cores in total.

\section{Twelve legs}\label{sec:twelve}

The same programs show that a spider with twelve legs is graceful if all its
legs have length between \(2\) and \(30\). Four supplied legs and eight others suffice
except for \(83\) lists with a leg of length at least \(13\), for which we found
explicit hub-zero labelings of eight legs, and for some lists with all legs at most
\(12\). Of the latter, \(85\) need an explicit labeling of the whole spider.

We do not know how to treat twelve legs of arbitrary length. In the \(83\) lists seven
legs are short and nearly equal, and the other five are longer and nearly equal. What is
missing is a construction, for all lengths, of hub-zero labelings
for groups such as \((4,4,4,4,4,4,4,25)\). For eleven legs the corresponding
obstruction was removed by the constructions of Section~\ref{sec:pairs}. It would be more satisfying to
have an argument that does not depend on the number of legs.

\paragraph{Use of generative AI.}
We used generative AI systems to develop and review the proof, to write the
programs, and to prepare the manuscript. We directed the search, checked the proof
and take full responsibility for the manuscript.

\phantomsection
\addcontentsline{toc}{section}{\refname}
\bibliographystyle{amsplain}
\bibliography{biblio}
\authoraddresses
\end{document}